\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amssymb,mathtools,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P08},pdfsubject={DOI: 10.5281/zenodo.23355626},pdfkeywords={CF Dependence, P08, 10.5281/zenodo.23355626}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\lc}{\operatorname{lc}}
\begin{document}
\title[Critical values of the Chebyshev defect]{Critical values, resultants and norms\ of the Chebyshev defect}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355626}{10.5281/zenodo.23355626}.}
\date{13 October 2026}

\begin{abstract}
For $d\ge3$ let $F_d(c)=c^d-T_d(c)$ and let $C_d$ be its uniform norm
on $[-1,1]$. We connect the critical geometry of this defect with a
single cyclotomic resultant. The critical values at distinct positive
critical points have distinct absolute values; a pair of monotone
algebraic branches proves this without estimates on the spacing of
critical points. Writing $N=d-1$, we obtain
\[
 \disc F_d=d^d(2^N-1)P_d,\qquad
 P_d=\prod_{\substack{\omega^N=1\\\omega\ne1}}
          \bigl(2^N-(1+\omega)^N\bigr).
\]
This discriminant identity is unconditional. The degree and norm of
$C_d$ follow from the same critical product under irreducibility of the
associated polynomial $A_d$; the hypothesis is already known to hold
for every even $d$ with $\gcd(v_2(d),d/2-1)=1$ (hence for
$d\equiv2\pmod4$), as well as further families in the companion
arithmetic paper. The norm formula has different multiplicities in odd
and even degree.
We factor $P_d$ into cyclotomic norms and describe its prime divisors by
the torsion line $2v-u=1$, retaining the exceptional point in characteristics
dividing $N$. For odd prime-power indices, the double contact with the subtorus
$u=v^2$ determines exact valuations. A separate cyclotomic-layer
argument gives the exact dyadic valuation at every index. A Gaussian
lattice-sum analysis determines the square-root correction to the large
resultant, while the companion density-one irreducibility theorem makes
the degree and norm formulas unconditional for almost all even indices.
\end{abstract}
\maketitle

\section{The question and the proof mechanism}\label{sec:intro}
A maximum may single out one real critical point, whereas arithmetic
must account for its entire Galois orbit. For the polynomial
\begin{equation}\label{eq:defect}
 F_d(c)=c^d-T_d(c),\qquad C_d=\max_{-1\le c\le1}|F_d(c)|,
 \qquad N=d-1,\quad \Lambda_d=2^N-1,
\end{equation}
this distinction is particularly concrete. The universal characteristic-function
problem identifies $C_d$ and its first-lobe maximizer
\cite[Theorem~4.1 and Corollary~4.2]{P01}.
The present paper asks a different question: what are the arithmetic
invariants of all critical values, and when do they give the norm of
that one maximal value?

Two polynomials $A_d,W_d$ record, respectively, critical points and
interior zeros in the coordinate $x=(1-c^2)/c^2$. The local arithmetic
of $A_d$ is developed in \cite{P03}; we use its root structure by citation,
not its irreducibility as an unconditional premise. We first show that
critical values do not collide after the unavoidable symmetry $c\mapsto-c$
is removed. We then compute their product by evaluating a resultant at
the explicitly known zeros of $U_{d-2}$. This avoids choosing square roots
in a quadratic parametrization. One product gives three successive conclusions:
\begin{enumerate}
\item an unconditional formula for the polynomial discriminant;
\item a conditional degree and norm formula for $C_d$;
\item a cyclotomic description of prime divisors and their local multiplicities.
\end{enumerate}
The distinction between the first two conclusions is essential. Simple
critical points alone do not imply distinct critical values: the ordinary
$T_d$ has only the values $1$ and $-1$ at its critical points. Nor does a
product over several rational factors equal the norm from one of them.

Discriminants of Chebyshev-related families are already a developed subject.
Tran studies cosine-product families and integral transforms of Chebyshev
polynomials \cite{TranGenerating,TranMutt}. Sawa and Uchida derive formulas
for classical quasi-orthogonal families \cite{SawaUchida}, and Matsumura
generalizes such discriminant formulas \cite{Matsumura}. Dilcher, Kim and
Stolarsky study reciprocal companion sequences defined by a modified
Chebyshev generating function \cite{DKS}. Those displayed families differ
from the monomial defect in \eqref{eq:defect}; the resultant--discriminant
identity itself is standard and is not a new general method here.
Our subject is the specific link between the critical-value separation,
the cyclotomic product and the conditional field norm for $F_d$.

Throughout, $T_j,U_j$ denote Chebyshev polynomials of the first and second
kinds, respectively. We use their trigonometric definitions and the
standard derivative relation $T_d'=dU_{d-1}$ \cite[\S\S18.5,18.9]{DLMF}.
For a degree-$n$ polynomial $f$ with leading coefficient $a$, our conventions are
\[
 \Res(f,g)=a^{\deg g}\prod_{f(\alpha)=0}g(\alpha),\qquad
 \disc f=(-1)^{n(n-1)/2}a^{-1}\Res(f,f').
\]
Products count roots with multiplicity. All valuations satisfy $v_p(p)=1$.

\section{Zero and critical companions}\label{sec:companions}
To distinguish the two uses of $U$, write $\mathcal U_j(P,Q)$ and
$\mathcal V_j(P,Q)$ for the Lucas sequences with recurrence
$X_{j+1}=PX_j-QX_{j-1}$, initial values
$\mathcal U_0=0,\mathcal U_1=1$ and $\mathcal V_0=2,\mathcal V_1=P$.
Set
\begin{align}
 A_d(x)&=\mathcal U_d(2,1+x)-1
       =\sum_{j=0}^{\lfloor(d-1)/2\rfloor}(-1)^j\binom d{2j+1}x^j-1,
       \label{eq:Ad}\\
 W_d(x)&=\frac{\mathcal V_d(2,1+x)-2}{x}
       =2\sum_{j=1}^{\lfloor d/2\rfloor}(-1)^j\binom d{2j}x^{j-1}.
       \label{eq:Wd}
\end{align}
We use the following facts from \cite[Proposition~2.1]{P03}:
$A_d$ has $m=\lfloor(d-1)/2\rfloor$ simple positive roots; its leading
coefficient is $(-1)^m$ for odd $d$ and $(-1)^m d$ for even $d$.
The source and deformation interpretation of the two Lucas sequences is
studied separately in \cite{P09}.

\begin{proposition}[The companion geometry]\label{prop:companions}
For $c\ne0$ and $x=(1-c^2)/c^2$,
\begin{equation}\label{eq:companions}
 F_d(c)=-\tfrac12 c^d xW_d(x),\qquad
 F_d'(c)=-dc^{d-1}A_d(x).
\end{equation}
The polynomial $F_d$ has $d$ simple real zeros in $[-1,1]$, including
$-1$ and $1$, and $d-1$ simple critical points in $(-1,1)$.
The roots of $W_d$ are positive and simple, and interlace with those of
$A_d$. If $d$ is even, $0$ is one additional critical point, not represented
by a finite root of $A_d$; if $d$ is odd, $0$ is instead a zero of $F_d$.
\end{proposition}
\begin{proof}
For $c=\cos\theta>0$ and $x=\tan^2\theta$, the two Lucas roots are
$1\pm i\sqrt{x}$. Hence
\[
 \mathcal V_d(2,1+x)=2\cos(d\theta)/c^d,\qquad
 \mathcal U_d(2,1+x)=U_{d-1}(c)/c^{d-1}.
\]
These identities give \eqref{eq:companions}, first on $(0,1)$ and then
as rational identities. They do not discard any value at $c=0$, which
is treated directly by parity.

At $c_k=\cos(k\pi/d)$, $1\le k\le d-1$, one has
$F_d(c_k)=c_k^d-(-1)^k$, with strict alternating signs.
There is a zero in each of the $d-2$ intervals between consecutive
interior $c_k$, and also the two endpoint zeros. The degree is $d$,
so these exhaust the zeros and are simple. Rolle's theorem supplies all
$d-1$ simple critical points. The positive interior zeros and the positive
critical points alternate. Their numbers equal $\deg W_d=\lfloor d/2\rfloor-1$
and $\deg A_d=m$, respectively. The strictly decreasing change of
coordinate $x=c^{-2}-1$ gives the claimed interlacing and exhausts the
roots of $W_d$. The assertions at $c=0$ follow from parity and the simple
zeros just established.
\end{proof}

The maximal value $C_d$ occurs at the positive critical point selected
in \cite[Corollary~4.2]{P01}. The next argument concerns
\emph{every} positive critical point, not just that maximizer.

\section{Why the critical values are distinct}\label{sec:values}
At a critical point $\gamma$, the recurrence
$T_d(c)=cU_{d-1}(c)-U_{d-2}(c)$ gives the useful identity
\begin{equation}\label{eq:criticalvalue}
 F_d(\gamma)=U_{d-2}(\gamma),
 \qquad U_{d-1}(\gamma)=\gamma^{d-1}.
\end{equation}
The stationary equation also leaves only two possible values at a fixed
positive coordinate $x=\tan^2\theta$. Their monotonicity replaces estimates
on the distances between stationary angles.

\begin{lemma}[Two monotone value branches]\label{lem:branches}
For $d\ge3$ and $x>0$, put
\[
 a(x)=(1+x)^{-d/2},\quad b(x)=\sqrt{1-x(1+x)^{-d}},\quad
 V_\pm(x)=a(x)\pm b(x).
\]
Both $V_+$ and $V_-$ are strictly decreasing, and
\[
 1<V_+(x)<2,\qquad -1<V_-(x)<0.
\]
At a positive critical point with coordinate $x$, $F_d$ is one of
$V_+(x),V_-(x)$. Consequently its absolute values at distinct positive
critical points are nonzero and pairwise distinct.
\end{lemma}
\begin{proof}
Write $D=d-1$. Differentiation gives
\[
 V_\pm'(x)=\frac{a(x)}{2(1+x)}
       \left[-d\pm\frac{a(x)(Dx-1)}{b(x)}\right].
\]
The radicand in $b$ is positive. Both derivatives are negative if
$|a(Dx-1)|<db$. Squaring positive quantities reduces this to
\[
 \frac{1+D^2x}{(1+x)^D}<d^2.
\]
Bernoulli's inequality proves it directly:
\[
 1+D^2x\le D(1+Dx)\le D(1+x)^D<d^2(1+x)^D.
\]
The limits at zero and infinity give the two stated ranges.
At stationarity,
$\sin(d\theta)=\sin\theta\cos^{d-1}\theta$; therefore
$\cos^2(d\theta)=1-x(1+x)^{-d}$ and
$F_d(\cos\theta)=a\pm b$. On one branch the positive values strictly
decrease; on the other their absolute values strictly increase. The
two absolute-value ranges are disjoint, proving the last assertion.
\end{proof}

For even $d$, the extra critical value at zero is
$F_d(0)=(-1)^{d/2+1}$, of modulus one, and is thus distinct from both ranges.
The full list of critical values still contains the duplications forced
by $F_d(-c)=(-1)^d F_d(c)$. We will keep these duplications when taking
products, and remove them only when counting conjugates of one value.

\section{One torsion resultant gives the discriminant}\label{sec:resultant}
Define the geometric sum (not necessarily a cyclotomic polynomial)
\[
 S_N(u)=1+u+\cdots+u^{N-1}
\]
and the positive integer
\begin{equation}\label{eq:Pd}
 P_d=\Res_u\bigl(S_N(u),2^N-(1+u)^N\bigr)
     =\prod_{\substack{\omega^N=1\\\omega\ne1}}
         \bigl(2^N-(1+\omega)^N\bigr).
\end{equation}
It is integral because it is a resultant of integral polynomials.
It is strictly positive: for a nontrivial complex $N$th root $\omega$,
$|1+\omega|<2$, and $(1+\omega)^N$ is real. The latter assertion follows
also by complex conjugation, using $\omega^N=1$.

\begin{lemma}[The full critical product]\label{lem:product}
If $\gamma_1,\ldots,\gamma_N$ are all the critical points of $F_d$, then
\begin{equation}\label{eq:product}
 \prod_{j=1}^N |F_d(\gamma_j)|=\frac{P_d}{\Lambda_d^{N-1}}.
\end{equation}
\end{lemma}
\begin{proof}
Rather than parametrize the unknown critical points, evaluate
$\Res(F_d',U_{N-1})$ at the known roots
$\beta_k=\cos(k\pi/N)$ of $U_{N-1}$, $1\le k<N$.
Here $U_N(\beta_k)=(-1)^k$, and consequently
\[
 |F_d'(\beta_k)|=d\bigl(1-(-1)^k\beta_k^N\bigr).
\]
For $\omega_k=e^{2\pi i k/N}$,
\[
 (1+\omega_k)^N=2^N(-1)^k\beta_k^N.
\]
Since $\lc U_{N-1}=2^{N-1}$, evaluation on these roots gives
\[
 |\Res(F_d',U_{N-1})|
 =2^{N(N-1)}d^{N-1}\prod_{k=1}^{N-1}
        \bigl(1-(-1)^k\beta_k^N\bigr)
 =d^{N-1}P_d.
\]
Evaluation on the roots of $F_d'$ instead, using
$|\lc F_d'|=d\Lambda_d$ and \eqref{eq:criticalvalue}, gives
\[
 |\Res(F_d',U_{N-1})|
   =(d\Lambda_d)^{N-1}\prod_{j=1}^{N}|F_d(\gamma_j)|.
\]
Equating the two expressions proves \eqref{eq:product}.
Both products use the full root lists and their exact degrees; there
is no square-root correction.
\end{proof}

\begin{theorem}[Unconditional discriminant]\label{thm:disc}
For every $d\ge3$,
\begin{equation}\label{eq:disc}
 \disc F_d=d^d\Lambda_d P_d.
\end{equation}
\end{theorem}
\begin{proof}
The standard discriminant--derivative identity and
$|\lc F_d|=\Lambda_d$ give
\[
 |\disc F_d|=d^d\Lambda_d^{d-1}
               \prod_{j=1}^{d-1}|F_d(\gamma_j)|.
\]
Insert \eqref{eq:product}. The discriminant is positive because all
zeros are distinct and real, as proved in Proposition~\ref{prop:companions}.
\end{proof}

\begin{proposition}[Cyclotomic layers]\label{prop:orders}
For $e\mid N$, $e>1$, let $\zeta_e$ be a primitive $e$th root of unity and set
\[
 \Pi_e=\Nm_{\Q(\zeta_e)/\Q}
        \bigl(2^N-(1+\zeta_e)^N\bigr).
\]
Then
\begin{equation}\label{eq:orders}
 P_d=\prod_{\substack{e\mid N\\e>1}}\Pi_e.
\end{equation}
If $2\mid N$ then $\Pi_2=2^N$. If $3\mid N$ then
$\Pi_3=(2^N-(-1)^N)^2$.
In fact, $P_d$ is a positive integer square.
\end{proposition}
\begin{proof}
Partition the roots in \eqref{eq:Pd} by their exact orders.
This gives \eqref{eq:orders}; substitution gives the two special layers.
For $e>2$, the element $2^N-(1+\zeta_e)^N$ is in the maximal real
subfield, because $e\mid N$. Its norm from the full cyclotomic field
is the square of its integral norm from that real subfield. For $e=2$,
$N$ is even and $2^N$ is also a square. All factors are positive.
\end{proof}

Thus the square class of $\disc F_d$ is the square class of $\Lambda_d$
for even $d$, and of $d\Lambda_d$ for odd $d$.
This is a direct consequence of the displayed product, not an assertion
of irreducibility or of a particular Galois group.

\section{From the critical product to the norm of one value}\label{sec:norm}
The preceding computation used every critical point. To turn it into a
field norm, we must identify which of those values are conjugate to $C_d$.
The separation lemma supplies the part that simplicity of the critical
points alone cannot provide.

\begin{theorem}[The field of a critical value]\label{thm:degree}
Let $m=\lfloor(d-1)/2\rfloor$.
If $d$ is even, for every root $x$ of $A_d$ and
$c=(1+x)^{-1/2}$ one has
\begin{equation}\label{eq:factorwise}
 \Q(F_d(c))=\Q(x).
\end{equation}
This conclusion holds on each irreducible rational factor of $A_d$.
If $A_d$ is irreducible, then
\begin{equation}\label{eq:degree}
 [\Q(C_d):\Q]=
 \begin{cases}
 d-1,&d\text{ odd},\\
 d/2-1,&d\text{ even}.
 \end{cases}
\end{equation}
\end{theorem}
\begin{proof}
Put
\[
 Z_d(x)=\sum_{j=0}^{\lfloor d/2\rfloor}(-1)^j\binom d{2j}x^j,
 \qquad F_d(c)=\frac{1-Z_d(x)}{(1+x)^{d/2}}.
\]
For even $d$ this is a rational function of $x$, with no pole on the
roots of $A_d$. All conjugates of $x$ are simple positive roots of $A_d$.
By Lemma~\ref{lem:branches} their values are distinct. The number of
conjugates of $F_d(c)$ therefore equals $[\Q(x):\Q]$, proving
\eqref{eq:factorwise} and the even case of \eqref{eq:degree}.

Now let $d=2m+1$ and assume $A_d$ irreducible. Set $K=\Q(x)$.
Then $[K:\Q]=m$, and
\[
 v:=F_d(c)=c\,R(x),\qquad
 R(x)=\frac{1-Z_d(x)}{(1+x)^m}\in\Q(x),\qquad R(x)\ne0.
\]
The squares $v^2$ at the $m$ conjugates of $x$ are distinct by
Lemma~\ref{lem:branches}; hence $\Q(v^2)=K$.
The monic minimal polynomial of $x$ is $(-1)^m A_d$, so
\begin{equation}\label{eq:oddnorm}
 \Nm_{K/\Q}(1+x)=A_d(-1)
     =\sum_{j=0}^m\binom d{2j+1}-1=2^{2m}-1.
\end{equation}
This integer is strictly between $(2^m-1)^2$ and $(2^m)^2$.
Consequently $\Nm_{K/\Q}((1+x)^{-1})$ is not a rational square,
so $(1+x)^{-1}$ is not a square in $K$.
Adjoining $c$ therefore doubles the degree. Since $\Q(v)$ contains
$K=\Q(v^2)$ and $c=v/R(x)$, it equals $K(c)$ and has degree $2m$.
The same argument applies to the maximal positive value selected by $C_d$.
\end{proof}
An independent arithmetic result, \cite[Proposition~2.2]{P03}, proves irreducibility
of $A_d$ for every even $d$ satisfying
$\gcd(v_2(d),d/2-1)=1$; thus the degree conclusion of
Theorem~\ref{thm:degree} is unconditional on this class, including
all $d\equiv2\pmod4$.

\begin{theorem}[Conditional norm of the extremal value]\label{thm:norm}
If $A_d$ is irreducible over $\Q$, then
\begin{equation}\label{eq:norm}
 \left|\Nm_{\Q(C_d)/\Q}(C_d)\right|^{\epsilon_d}
       =\frac{P_d}{\Lambda_d^{d-2}},\qquad
 \epsilon_d=\begin{cases}1,&d\text{ odd},\\2,&d\text{ even}.\end{cases}
\end{equation}
\end{theorem}
\begin{proof}
For odd $d$, Theorem~\ref{thm:degree} shows that all $d-1$ values
at the critical points are precisely the distinct conjugates of $C_d$.
Their absolute product is \eqref{eq:product}.
For even $d$, the $m=d/2-1$ values at positive critical points are
precisely the conjugates. Negative critical points duplicate them,
and the remaining critical point $0$ contributes absolute value one.
Thus the full absolute product is the square of the absolute norm.
\end{proof}
For even $d$ with $\gcd(v_2(d),d/2-1)=1$,
\cite[Proposition~2.2]{P03} supplies the hypothesis; therefore
\eqref{eq:norm} holds without an additional irreducibility
assumption in this class (in particular when $d\equiv2\pmod4$).

The factorwise even statement does not prove irreducibility of $A_d$.
If $A_d$ is reducible, it identifies separate value fields and their
separate norms; the product in \eqref{eq:product} must not be assigned to
one chosen factor. Concrete irreducible families may be supplied by
\cite[Theorem~1.1]{P03} without entering the proof of
Theorem~\ref{thm:disc}.

\section{Prime divisors and a double torsion contact}\label{sec:primes}
Formula \eqref{eq:Pd} turns prime divisibility into a common-root problem.
In good characteristic this is a geometric intersection away from the
trivial torsion point. In bad characteristic that point cannot be removed
from the reduction simply because it was removed in characteristic zero.
The phrase \emph{double torsion contact} refers to the substitution
$u=v^2$ in the line $2v-u=1$: it becomes $(v-1)^2=0$ at
$(u,v)=(1,1)$. In the valuation calculation, with
$(u,v)=(\zeta^2,\zeta)$, one has
$h=(2\zeta-1-\zeta^2)/(2\zeta)=-(\zeta-1)^2/(2\zeta)$,
so $v_p(h)=2v_p(1-\zeta)$ for odd $p$.
This explains the doubled local contribution; it is a specific intersection multiplicity,
not a general claim about all torsion points.

\begin{theorem}[Good and exceptional odd primes]\label{thm:primes}
Let $q$ be an odd prime. Then $q\mid P_d$ if and only if
\[
 q\mid N\quad\text{or}\quad
 \exists\omega\in\overline{\F}_q:\quad
 \omega^N=1,\quad\omega\ne1,\quad
       \left(\frac{1+\omega}{2}\right)^N=1.
\]
In particular, if $q\nmid N$, this is equivalent to the line
$2v-u=1$ meeting $\mu_N\times\mu_N$ outside $(1,1)$.
Over $\C$ the only such intersection is $(1,1)$.
\end{theorem}
\begin{proof}
The reduction of the monic $S_N$ retains its degree, so its resultant
with $2^N-(1+u)^N$ vanishes precisely when they have a common root.
At $u\ne1$ the roots of $S_N$ are exactly the nontrivial $N$th roots
of unity, and $v=(1+u)/2$ gives the line equation. At $u=1$, the second
polynomial always vanishes, while $S_N(1)=N$ vanishes exactly if $q\mid N$.
This proves the disjunction and the good-prime equivalence.
Over $\C$, equality in $|1+u|\le2$ for $|u|=1$ forces $u=1$ and then $v=1$.
\end{proof}

For example, $N=3$ gives $P_4=81$. In characteristic three there is
no geometric point in $\mu_3$ other than $1$, yet the resultant vanishes.
This is the exceptional alternative in the theorem, not a nontrivial
torsion intersection.

The next proposition makes the forced local contribution explicit.
It uses only the cyclotomic layers, and does not assume irreducibility
of $A_d$.

\begin{proposition}[Forced local valuations]\label{prop:local}
For every $N\ge2$,
\begin{equation}\label{eq:binary}
 v_2(P_{N+1})=N v_2(N).
\end{equation}
Let $p$ be odd and $a=v_p(N)\ge1$. The layers of orders
$p,p^2,\ldots,p^a$ contribute exactly
\begin{equation}\label{eq:forced}
 B_p(a)=\frac{(p+2)(p^a-1)}{p-1}-a
\end{equation}
to $v_p(P_{N+1})$. Hence $v_p(P_{N+1})\ge B_p(a)$, with equality
when $N=p^a$.
In particular, for an odd prime $p$,
\begin{equation}\label{eq:prime}
 v_p(P_{p+1})=p+1.
\end{equation}
\end{proposition}
\begin{proof}
We first recall the local size of a cyclotomic parameter. If $\zeta$ has
exact order $p^j$, then
\[
 v_p(1-\zeta)=\frac1{p^{j-1}(p-1)}.
\]
Indeed $\Phi_{p^j}(1+X)$ is Eisenstein at $p$: its reduction is
$X^{p^{j-1}(p-1)}$ and its constant term is $p$.
The same assertion follows by taking the norm of $1-\zeta$.

Suppose first that $p$ is odd. Write $N=p^a M$, $p\nmid M$.
On the layer of exact order $p^j$, squaring permutes the roots, so we
may write $\omega=\zeta^2$. Put
\[
 w=\zeta+\zeta^{-1},\qquad h=(2-w)/2.
\]
Since $\zeta^N=1$,
$(1+\omega)^N=w^N=2^N(1-h)^N$, and
\[
 v_p(h)=\frac{2}{p^{j-1}(p-1)}.
\]
For $v_p(t)>0$, the binomial expansion gives
\[
 v_p\bigl((1+t)^p-1\bigr)
  =\min\{1+v_p(t),p v_p(t)\}
\]
whenever the two quantities differ. Starting from the displayed valuation
of $h$, the first $j-1$ iterations multiply it by $p$, and all subsequent
iterations add one. The equality case never occurs, since $p$ is odd.
Raising finally to the $p$-unit exponent $M$ does not change the valuation.
Thus every factor on this layer has valuation
\[
 a-j+1+\frac2{p-1}.
\]
There are $p^{j-1}(p-1)$ factors. Summing over $1\le j\le a$ gives
\[
 \sum_{j=1}^a p^{j-1}(p-1)
       \left(a-j+1+\frac2{p-1}\right)
 =\frac{(p+2)(p^a-1)}{p-1}-a.
\]
The other cyclotomic factors are algebraic integers and contribute
nonnegative valuations. If $N=p^a$ there are no other factors.

For $p=2$, write $N=2^s M$, $M$ odd. A root of unity whose odd part
is nontrivial reduces to a value other than $1$; its factor
$2^N-(1+\omega)^N$ is a unit. Indeed, $X^M-1$ is separable modulo $2$ for odd $M$, and the
unique odd-order lift of the residue root $1$ is $1$ itself. Hence an
odd-order root $\omega\ne1$ has $1+\omega$ a $2$-adic unit.
If $s=0$ this accounts for every factor. Otherwise $\omega=-1$
contributes $N$. On the layer of exact order $2^j$, $2\le j\le s$,
$-\omega$ also has exact order $2^j$ and
\[
 v_2(1+\omega)=2^{1-j}<1.
\]
The valuations of $2^N$ and $(1+\omega)^N$ are different, so each factor
has valuation $N/2^{j-1}$. The $2^{j-1}$ factors on that layer contribute
$N$. There are $s$ nontrivial dyadic layers in all, proving \eqref{eq:binary}.
\end{proof}

\begin{corollary}[Prime-index norm]\label{cor:normprime}
For every odd prime $p$ one has
\[
 v_p\!\left(\Nm_{\Q(C_{p+1})/\Q}(C_{p+1})\right)=\frac{p+1}{2}.
\]
\end{corollary}
\begin{proof}
By \cite[Corollary~2.4]{P03}, $A_{p+1}$ is Eisenstein
at $p$, hence irreducible. Use \eqref{eq:norm} and \eqref{eq:prime}.
Here $d=p+1$ is even and
$p\nmid2^p-1$, so the denominator in the norm formula is a $p$-unit.
\end{proof}

\begin{corollary}[A visible family of odd divisors]\label{cor:plus}
If $N$ is odd, every prime $q\ne3$ dividing $2^N+1$ divides $P_{N+1}$.
\end{corollary}
\begin{proof}
Such $q$ is odd. In $\F_q$ take $u=-2$ and $v=-1/2$.
Then $u^N=v^N=1$ and $2v-u=1$. Since $q\ne3$, $u\ne1$;
apply Theorem~\ref{thm:primes}.
\end{proof}

The related Wendt resultant
$\operatorname{Res}(u^N-1,(1+u)^N-1)$ has its own long
arithmetic history (Lehmer~\cite{LehmerWendt}, Fee--Granville~\cite{FeeGranvilleWendt}, and Helou~\cite{HelouWendt}). Our torsion
line is $2v-u=1$, whereas Wendt's corresponding line is $v=1+u$.
The doubled local valuation at $(1,1)$ is therefore not identified with
a Wendt-divisor theorem. Earlier resultant and discriminant constructions
for Chebyshev families include Dilcher--Stolarsky~\cite{DilcherStolarsky}.
No claim of priority over these constructions is made solely from the
form of the special $F_d$ identity; its precise novelty requires a
separate comparison.

\section{Size of the critical-value resultant}\label{sec:strength-asymptotic}
The exact product for $P_d$ raises a natural question: how much of its
very large size is explained by the trivial factor $2^{N(N-1)}$?
Only roots of unity close to $1$ or $-1$ contribute to the remaining
main term. Their angular scale is $N^{-1/2}$, which leads to a
Gaussian lattice sum and a square-root, rather than linear,
correction.

\begin{theorem}[Asymptotic critical-value product]
\label{thm:strength-asymptotic}
Set $N=d-1$ and
$\kappa=\zeta(3/2)/(2\sqrt\pi)$.  As $N\to\infty$,
\begin{align*}
 \log P_d&=N(N-1)\log2-\kappa\sqrt N
                    +\log(2N)+O(N^{-1/2}),\\
 \log|\disc F_d|&=d\log d+N^2\log2
                    -\kappa\sqrt N+\log(2N)+O(N^{-1/2}).
\end{align*}
Consequently, on every index for which $A_d$ is irreducible,
\[
 \bigl|\Nm_{\Q(C_d)/\Q}(C_d)\bigr|^{\epsilon_d}
 =2N\exp(-\kappa\sqrt N)\bigl(1+O(N^{-1/2})\bigr).
\]
The last formula is conditional on irreducibility; the product and
discriminant asymptotics are not.
\end{theorem}
\begin{proof}
Writing $\omega=e^{2\pi i k/N}$ in~\eqref{eq:Pd} gives
\[
 \frac{P_d}{2^{N(N-1)}}
 =\prod_{k=1}^{N-1}
   \left(1-(-1)^k\cos^N\frac{\pi k}{N}\right).
\]
The factors at $k$ and $N-k$ are equal.
Put $a=\pi^2/(2N)$.
For $k\le N^{3/4}$, the Taylor estimate
$\log\cos x=-x^2/2+O(x^4)$ gives, uniformly,
\[
 0\le e^{-ak^2}-\cos^N(\pi k/N)
 \le C e^{-ak^2}\frac{k^4}{N^3}.
\]
For even $k$, the mean-value estimate for $\log(1-u)$
divides this difference by at most $1-e^{-ak^2}$; for odd $k$,
$\log(1+u)$ is $1$-Lipschitz on $[0,1]$.
When $k\le\sqrt N$, the even contributions are therefore
$O(k^2/N^2)$ each and sum to $O(N^{-1/2})$; the odd contributions
are bounded by $O(N^{-3}\sum_{k\le\sqrt N}k^4)=O(N^{-1/2})$.
For $\sqrt N<k\le N^{3/4}$, their total is bounded by
$CN^{-3}\sum_{k\ge1}k^4e^{-ak^2}=O(N^{-1/2})$.
For $N^{3/4}<k\le N/2$, the original and Gaussian terms
are $O(e^{-cN^{1/2}})$, even after summation. Consequently,
\[
 \sum_{1\le k\le N/2}
 \left|\log\bigl(1-(-1)^k\cos^N(\pi k/N)\bigr)
 -\log\bigl(1-(-1)^k e^{-ak^2}\bigr)\right|
 =O(N^{-1/2}).
\]
The Gaussian sum can be extended to infinity at an exponentially
small cost. We obtain
\[
 \log\frac{P_d}{2^{N(N-1)}}=2E(a)+2O(a)+O(N^{-1/2}),
\]
where
\[
 E(a)=\sum_{j\ge1}\log(1-e^{-4aj^2}),\qquad
 O(a)=\sum_{j\ge0}\log(1+e^{-a(2j+1)^2}).
\]
The following Mellin treatment is an instance of the classical
harmonic-sum method~\cite{FlajoletGourdonDumas}; the specific
critical-value product is the object evaluated here.
The Mellin representations, initially on a vertical line
$\Re s>1/2$, are
\begin{align*}
 E(a)&=-\frac1{2\pi i}\int
    \Gamma(s)\zeta(s+1)\zeta(2s)(4a)^{-s}\,ds,\\
 O(a)&=\frac1{2\pi i}\int
    \Gamma(s)\eta(s+1)(1-2^{-2s})\zeta(2s)a^{-s}\,ds,
\end{align*}
with $\eta(s)=(1-2^{1-s})\zeta(s)$.
Moving the contours left across $s=1/2$ and $s=0$ yields
\[
 2E(a)+2O(a)
 =-\frac{\sqrt\pi\,\zeta(3/2)}{2\sqrt{2a}}
   +2\log(2\pi)-\log(4a)+O(a^{1/2}).
\]
Here $s=1/2$ supplies the square-root term; the pole at zero
comes only from $E$, since $1-2^{-2s}$ cancels it in $O$.
The remainder on $\Re s=-1/2$ is $O(a^{1/2})$ by the
gamma-factor decay. Using $a=\pi^2/(2N)$ gives the first formula.
The discriminant identity~\eqref{eq:disc},
$\log(2^N-1)=N\log2+O(2^{-N})$, and the norm
identity~\eqref{eq:norm} give the others.
\end{proof}

\begin{corollary}[Unconditional norms on a density-one class]
\label{cor:strength-density-norm}
For every even $d\ge2^{19}$ which is not a perfect odd power,
the degree and norm formulas of Theorems~\ref{thm:degree}
and~\ref{thm:norm} are unconditional.
The excluded even indices have natural density zero.
\end{corollary}
\begin{proof}
The dyadic single-slope criterion in~\cite[Proposition~2.2]{P03}
covers $v_2(d)=1$; the density-one nonpower theorem in
\cite[Theorem~7.1]{P14} covers all remaining indices under the
stated hypothesis.
Its possible exceptions are a subset of odd perfect powers,
which have density zero.
\end{proof}

\section{Examples and scope}\label{sec:scope}
For $d=3$, $F_3(c)=3c-3c^3$, its critical values are $\pm2/\sqrt3$,
and $P_3=4$. Thus $\disc F_3=324$ and the absolute norm of $C_3$ is $4/3$.
For $d=4$, $F_4(c)=-7c^4+8c^2-1$ has critical values $9/7,-1,9/7$;
$P_4=81$ and $\disc F_4=145152$. Its maximal value is rational and
its square, $81/49$, is the full absolute critical product.
These two cases display exactly why parity changes the norm exponent.

The exceptional-prime contribution is not always exhausted by the
prime-power layers when $N$ is composite. Formula~\eqref{eq:forced}
identifies the forced part; additional torsion orders can produce
further divisibility. Likewise, a prime divisor of $P_d$ need not be
a prime divisor of the numerator of the reduced norm: the denominator
$\Lambda_d^{d-2}$ in \eqref{eq:norm} must also be considered.

The discriminant formula holds for every $d\ge3$. The general norm theorem retains an irreducibility hypothesis;
companion results remove it for all even $d$ with
$\gcd(v_2(d),d/2-1)=1$, for prime-index families, and for every
even $d\ge2^{19}$ which is not an odd perfect power
(Corollary~\ref{cor:strength-density-norm}).
The resultant itself admits the unconditional asymptotic in
Theorem~\ref{thm:strength-asymptotic}; only the norm of one selected
critical value requires irreducibility.
The present article does not prove irreducibility of $A_d$ in general. The even factorwise statement describes what
survives when $A_d$ has several factors. Thus local factorization,
global irreducibility and critical-value arithmetic are complementary
questions, not interchangeable conclusions. Complete descriptions of
the odd divisors and their multiplicities at general composite $N$
remain beyond the formulas proved here.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}